\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Multilinear Secret Sharing with Singly Exponential Secret Length},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\pa}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\numberwithin{equation}{section}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sh}{\mathsf{S}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\title{\bfseries\fontsize{17}{20}\selectfont Multilinear Secret Sharing with\\[2pt] Singly Exponential Secret Length}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
How long must a secret be for linear sharing to beat the worst-case
exponent $1/2$ for a single field element? Fix any finite field $F$.
For every $n$ there is a common length $d_n=2^{O_F(n)}$ such that
every access structure on $n$ players admits a perfect linear scheme
for $d_n$ secret elements with at most $d_n 2^{0.34533 n+O_F(1)}$
share elements in total. Nir obtained an exponent of $0.494$ for the
information ratio of multilinear schemes for sufficiently long secrets.

Every fixed positive budget $\rho$ for the dimension exponent, however
small, permits a constant improvement on $1/2$ with $d_n\le 2^{\rho n}$.
Conversely, Nir's scalar counting bound implies that almost all access
structures require an exponentially long secret for any constant
improvement. The constants in the sufficient dimension can be very large.

The proof represents a truth table by a nested commutator. Each
differentiation operator reads the pattern in one block of players.
Local interpolation gives two expansions of different costs. We choose
their orientations and split the blocks so as to control both costs on
every path of the construction. Fixing the block size before increasing
$n$ makes the number of differentiation variables linear in $n$.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a search with OpenAI's Codex for improvements in
the complexity of secure computation. He asked the models to compare
the proposed results with recent work, selected the vector secret-sharing
problem for further development and requested independent checks before
publication.

OpenAI's GPT-6.3 Astra developed the commutator construction and
the interpolation and covering arguments. Codex organized the proof
around fixed blocks, derived the tradeoff with secret length and
wrote the paper. Separate Codex agents reviewed the construction
and formalized the argument in Lean, including the local estimates,
the dealer's joint privacy and the dimension bound. Codex also
checked the numerical inequalities by exact integer arithmetic.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

Can a linear scheme share a vector of secrets more cheaply per
coordinate than it can share one field element? We ask this for the
worst access structure on $n$ players. Nir~\cite[Theorems~1.1 and~1.8,
Corollary~1.9]{Nir} gave the sharp scalar exponent $1/2$ and an upper
exponent of $0.494$ for multilinear sharing with sufficiently long
secrets. We obtain $0.34533$ with singly exponential length and give a
bound for every smaller exponential budget.

Let $f\colon 2^{[n]}\to\{0,1\}$ be monotone, with $f(\varnothing)=0$
and $f([n])=1$. A set $x$ is authorized if $f(x)=1$. A multilinear
scheme over $F$ uses a secret $\sigma\in F^d$ and independent uniform
random field elements. Player $i$ receives $d_i$ field elements given
by a linear function of the secret and the randomness. Every authorized
set recovers the secret exactly. For every unauthorized set, the joint
law of its shares is the same for any two secrets. Write
\[
 \sh_d(f)=\min \frac{\sum_{i=1}^n d_i}{d}
\]
over these schemes. We suppress $F$ throughout. Replacing total length
by maximal length changes this ratio by a factor of at most $n$, so
the two conventions give the same exponential rate. All logarithms
are binary.

\begin{theorem}\label{main}
Fix a finite field $F$ and $0.345326<\beta<1/2$. There exists
$B=B(F,\beta)>0$ such that for all $n\ge1$ and $0\le\theta\le1$
there is a positive integer $d$, independent of $f$, satisfying
\begin{align*}
 \log d &\le B\theta n+O_{F,\beta}(1),\\
 \log\sh_d(f) &\le
   \left(\tfrac12-(\tfrac12-\beta)\theta\right)n+
       O_{F,\beta}(\log(n+1)).
\end{align*}
At $\theta=1$ the second upper bound can be taken to be
$\beta n+O_{F,\beta}(1)$.
\end{theorem}

\begin{corollary}\label{budget}
For each fixed $\rho>0$ there is a $\gamma>0$ such that
$d\le 2^{\rho n}$ suffices for $\sh_d(f)\le 2^{(1/2-\gamma)n+O(1)}$
uniformly over $f$. For almost all $f$, every $d$ satisfies
$\log \sh_d(f)\ge n/2-\log d-o(n)$.
\end{corollary}
\begin{proof}
Fix $\beta=0.34533$. Take $\theta=\min(1,\rho/(2B))$ and absorb the
logarithmic error into half the improvement for large $n$. For the
remaining finitely many sizes take $d=1$ and enlarge the constant.
Conversely, restricting the secret to $(s,0,\ldots,0)$ preserves
linearity, reconstruction and privacy. Thus $\sh_1(f)\le d\sh_d(f)$.
The result follows from the scalar bound~\cite[Theorem~1.8]{Nir}.
\end{proof}

In particular, at $\theta=1$ and $\beta=0.34533$, the ratio of scalar
to normalized vector cost is at least $2^{0.15467 n-o(n)}$ for almost
all $f$. A prescribed dimension $d'\ge d$ costs at most twice the
normalized length. Use independent copies of the scheme and pad the
last secret with zeros. This preserves joint privacy even when the
secret coordinates are correlated. These estimates concern vector
secrets. The complexity of sharing one bit by nonlinear maps is a
different question.

\pa{Related constructions}
Applebaum and Arkis~\cite{AA} use amortized conditional disclosure
of secrets to construct schemes for uniform access structures.
An earlier all-policy bound via this method appears in
\cite[Observation~1]{PA}. Beimel and Nir~\cite[Theorem~4.3]{BN} obtain polynomial asymptotic
information ratio for multislices of fixed width. Their policies
can be arbitrary within a bounded number of consecutive weight
levels, subject to monotonicity. Our construction allows unrestricted
width and explicitly controls the dimension. Khazaei~\cite{Khazaei}
proves an exponential lower bound for some explicit families, even
with arbitrary dimension.

\pa{Proof idea}
Write the identity matrix as a sum of contributions from players
belonging to an authorized set $x$ but absent from an unauthorized
set $y$. We need this simultaneously for all pairs $(x,y)$. Stacking
the contributions of a player into a block matrix gives a share cost
equal to its rank. We build the matrices from two evaluations of
the same truth table. In one evaluation all the arguments extend
$x$, and in the other all lie inside $y$. Subtracting gives the
identity because $f$ is monotone.

A scalar expansion of the truth table could be expensive. We use
matrix multiplication and commutators to keep the table in one
operator. Expanding a difference of ordered products places all row
factors before all column factors. The local work is to represent each
block cheaply in both orientations. We first give the reduction to
this local problem, including the exact dimension. We then solve it
using interpolation, an entropy estimate and a choice of weights that
depends on previous blocks.

\section{A matrix certificate for vector sharing}\label{certificate}

Let $X=f^{-1}(1)$, $Y=f^{-1}(0)$, and $V=K^D$ for a finite
extension $K/F$. For $i\in[n]$ consider a block matrix
$T_i\colon V^Y\longrightarrow V^X$. Require
\begin{equation}\label{support}
 T_i[x,y]=0\quad\text{if }i\notin x\setminus y,\qquad
 \sum_i T_i[x,y]=I_D\quad(x\in X,\ y\in Y).
\end{equation}
Such matrices also occur in the multi-target rank bound of
Khazaei~\cite[Lemma~3.4 and Theorem~3.1]{Khazaei}. We need the construction of
shares from the matrices.

\begin{lemma}\label{shares}
Under \eqref{support}, for $d=[K:F]D$ we have
$\sh_d(f)\le D^{-1}\sum_i\rank_K T_i$.
\end{lemma}
\begin{proof}
For $\sigma\in V$, draw $w\in V^Y$ uniformly subject to
$\sum_y w_y=\sigma$. Choose all blocks but one uniformly and solve
for the remaining block. Give player $i$ the coordinates of $T_iw$
in a fixed basis of its image. For $x\in X$ the players in $x$ can
sum their $x$-blocks to obtain $\sigma$ by \eqref{support}.
For $y\in Y$, adding $\sigma'-\sigma$ to $w_y$ bijects the two sample
spaces and preserves every share seen by $y$. This proves joint
privacy. A basis of $K$ over $F$ multiplies the secret and all
share lengths by $[K:F]$.
\end{proof}

We will in fact exhibit products $U_j(x)V_j(y)$ assigned to players
$i(j)$, with $U_j(x)=0$ when $i(j)\notin x$ and $V_j(y)=0$ when
$i(j)\in y$. Each product costs at most one copy of the secret.
Give $i(j)$ the vector $\sum_y V_j(y)w_y$. The decoder applies
$U_j(x)$ to the corresponding share and sums over $j$. The same
translation of $w$ proves privacy, since the changed coordinate is
annihilated by each $V_j$ seen by the coalition. This implementation
avoids computing bases of the images.

We record Khazaei's comparison~\cite[Theorem~3.1]{Khazaei}
with the Razborov--G\'al rank measure.
For any nonzero $F$-matrix $A$ on $X\times Y$, let $A_i$ be its
restriction to the rectangle $i\in x\setminus y$. Multiply the blocks
in \eqref{support} by $A[x,y]$. Their sum is $A\otimes I_D$.
Writing $A_i$ as a sum of rank-one matrices, each extended by zero,
shows that the contribution of player $i$ is a sum of $\rank A_i$
row and column scalings of $T_i$. Thus
\[
  \frac{\rank_F A}{\max_i\rank_F A_i}
  \le \frac{1}{D}\sum_i\rank_K T_i .
\]
Here extending scalars preserves ranks. Our upper bound therefore
applies also to the supremum of this particular rank ratio.
\section{From local interpolation to matrices}\label{local}

Fix an integer $H\ge1$ and put $Z=2^{[H]}$. For every pair of
subsets $x,y\in Z$ choose vectors $P(x,y),Q(x,y)\in K^Z$ satisfying
\begin{align}
 &\text{both coordinate sums equal one}, \nonumber\\
 &\supp P(x,y)\subseteq\{z:x\subseteq z\},\qquad
 \supp Q(x,y)\subseteq\{z:z\subseteq y\},\label{localprop}\\
 &P(x,y)=Q(x,y)\quad\text{whenever }x\subseteq y.\nonumber
\end{align}
The coefficients need no positivity. Partition $Z\times Z$ into
nonempty disjoint rectangles $R$. Within each $R$ require expansions
\begin{equation}\label{separate}
 P(x,y)=\sum_{\nu=1}^{r_R} A_\nu(x)b_\nu(y),\qquad
 Q(x,y)=\sum_{\nu=1}^{s_R} c_\nu(x)D_\nu(y)
\end{equation}
with $A_\nu,D_\nu$ vector-valued and $b_\nu,c_\nu$ scalar-valued.
The distinction between the two orientations is important. Set
\[
 C_H=\sum_R\max\{r_R,s_R\}.
\]

\begin{proposition}\label{outer}
Let $p$ be the characteristic of $F$ and $n=mH+s$ with
$m,s\ge0$. For any such local construction there are matrices
satisfying \eqref{support} with
\begin{equation}\label{outercost}
 D=p^{m2^H},\qquad
 \frac{\sum_i\rank_K T_i}{D}
 \le 2^m C_H^m\,2^{\ceil{s/2}}(m4^H+2s).
\end{equation}
\end{proposition}

\subsection{A representation of a truth table}
Use $m$ ordinary blocks of size $H$ and one last block of size $s$,
which may be empty. Index $m2^H$ tensor factors by $(j,z)\in[m]\times Z$.
Each factor has basis $e_0,\ldots,e_{p-1}$. On one factor define
\[
 M e_a=e_{a+1},\qquad \partial e_a=a e_{a-1},
\]
where subscripts are taken modulo $p$ and $a$ is read in $K$. Then
$[\partial,M]=\partial M-M\partial=I$. At the top index the
coefficient is $-(p-1)=1$ in $K$. Operators on different factors
commute. Write $M_{j,z}$ and $\partial_{j,z}$ for these operators
acting on the indicated factor of $V$, with identity elsewhere. The cyclic
shift also works when $p=2$.

Assign to a letter $z$ in block $j\le m$ the operator
$L_j(z)=\partial_{j,z}$. Assign to a last letter $u\in 2^{[s]}$ the
operator
\[
 L_*(u)=
 \sum_{(z_1,\ldots,z_m)\in Z^m} f(z_1,\ldots,z_m,u)
        M_{1,z_1}\cdots M_{m,z_m}.
\]
Extend each assignment linearly from letters, viewed as coordinate
vectors. The last operator stores the entire table. It does not
require any additional tensor factors.

\begin{lemma}\label{operator}
For each input $(a_1,\ldots,a_m,u)$ we have
\[
 [L_1(a_1),[L_2(a_2),\ldots,[L_m(a_m),L_*(u)]\ldots]]
     = f(a_1,\ldots,a_m,u)I_D .
\]
For $m=0$ the left side means $L_*(u)$.
\end{lemma}
\begin{proof}
Apply $[A,BC]=[A,B]C+B[A,C]$ to one monomial in $L_*$. Only
its $j$th factor can contribute to the commutator with $L_j(a_j)$.
That factor is replaced by the identity if $z_j=a_j$ and by zero
otherwise. The successive commutators leave exactly the required
coefficient times the identity.
\end{proof}

\subsection{The last block}
In this block split the positions into parts of sizes $\floor{s/2}$
and $\ceil{s/2}$. For local inputs $x=(x_L,x_R)$ and $y=(y_L,y_R)$
use point masses at the labels
\begin{equation}\label{last}
 P_*=(x_L,x_R\cup y_R),\quad
 W=(x_L,y_R),\quad Q_*=(x_L\cap y_L,y_R).
\end{equation}
They have the support and agreement properties of \eqref{localprop}
for $P_*,Q_*$. Fixing $y_R$ makes $P_*$ depend only on $x$.
Summing over possible fixed values with the corresponding indicators
on $y$ gives the first expansion in \eqref{separate}. Fixing $x_L$
gives the second. Both costs are at most $2^{\ceil{s/2}}$. A single
empty letter works when $s=0$. This use of a left and right split is
related to the scalar construction in~\cite{Nir}.

\subsection{Controlling rank without interchanging operators}
\begin{proof}[Proof of Proposition~\ref{outer}]
Extend the two factors of each summand in \eqref{separate} by zero
outside the row and column sets of its rectangle. This gives global
expansions of lengths at most $C_H$. Evaluate the
commutator on the $P$ vectors, including the last point mass.
Every tuple in the resulting sum contains the authorized row $x$.
By multilinearity and the unit sums the result is $I_D$. The same
calculation on $Q$ gives zero because every tuple is contained in
the unauthorized column $y$.

Expand the commutator into $2^m$ signed words. Each word uses each
operator once. In the order of a particular word, let $A_j,B_j$
denote the operators on $P,Q$, respectively, in position $j$.
The difference for this word is
\begin{equation}\label{telescope}
 \sum_{j=1}^{m+1} A_1\cdots A_{j-1}
              (A_j-B_j) B_{j+1}\cdots B_{m+1}.
\end{equation}
No change of order occurs. Use the first expansion in
\eqref{separate} in the prefix and the second in the suffix, moving
only scalars through the product. The prefix then contributes
row-dependent matrices with scalar column coefficients. The suffix
contributes column-dependent matrices with scalar row coefficients.

\pa{An ordinary block changes}
Fix the local column $y_j$ in at most $2^H$ ways. The difference
$A_j-B_j$ now depends only on the row. If it is nonzero,
\eqref{localprop} gives a player in $x_j\setminus y_j$. Partition the
rows according to the first such player and assign the product to
that player. Put the difference at the end of the row factor.
There are at most $H2^H\le4^H$ choices of the local column and
player. For each, the other blocks cost at most
$C_H^{m-1}2^{\ceil{s/2}}$ products $U(x)V(y)$ of $D\times D$
matrices. All restrictions on a product are rectangular, so we
extend the factors by zero. Stacking $U(x)$ vertically and $V(y)$
horizontally gives a block matrix of rank at most $D$.

\pa{The last block changes}
Use the identity
\[
 L_*(P_*)-L_*(Q_*) =
 (L_*(P_*)-L_*(W))+(L_*(W)-L_*(Q_*)).
\]
For the first difference fix $y_R$. The difference then depends only
on the row, so include it at the end of the row factor. It vanishes
unless $x_R\setminus y_R$ is nonempty. Split rows according to the
first player in that difference and assign the term to that player.
For the second difference fix $x_L$, split columns according to the
first element of $x_L\setminus y_L$, and put the difference at the
start of the column factor. The two operations together cost at most
$s\,2^{\ceil{s/2}}C_H^m$ products.

Sum all signed terms assigned to each player to obtain $T_i$.
Their support and sum satisfy \eqref{support}. Subadditivity of
rank, the $m$ ordinary changes and the single last change give
\eqref{outercost}, since $C_H\ge1$ and there are $2^m$ words.
The same count bounds the number of products used by the direct
implementation.
\end{proof}

\section{Choosing the local rectangles}\label{prices}

We prove that for any $\beta>0.345326$ one can fix $H$ and an extension
$[K:F]=H$ with
\begin{equation}\label{target}
                    1+\log C_H<\beta H.
\end{equation}
Write $H=Tt$ and divide a block into $T$ consecutive segments of
length $t$. On a segment, suppose that the logarithms of the two
expansion costs have prices $\lambda$ for $Q$ and $1-\lambda$ for $P$,
where $0\le\lambda\le1$. We first bound the weighted cost for any
prices, including the cost of partitioning the segment. We will then
choose prices so as to bound both costs over the whole block.

\subsection{Interpolation in either orientation}
Fix the two weights $at=|x|$ and $bt=t-|y|$ on this segment.
If $a+b>1$, take the point masses $P=e_x,Q=e_y$. Comparable pairs
are impossible and both costs are one. Otherwise let $h$ denote
binary entropy, with $0\log 0=0$, and set
\[
 L(a,b)=(1-b)h\left(\frac{a}{1-b}\right),\qquad
 U(a,b)=(1-a)h\left(\frac{b}{1-a}\right)
\]
using continuous endpoint values.

Assign distinct elements $\xi_z$ of $K$ to all subsets of the segment.
This is possible since $|K|\ge2^H$. Put $P=e_x$. For each $y$,
interpolate the vectors $e_z$ at $\xi_z$ for $z\subseteq y$ of
size $at$ by a vector polynomial of degree less than
$N=\binom{(1-b)t}{at}$. Evaluate at $\xi_x$ to obtain $Q$.
All coordinates outside this list vanish. The coordinate sum is
identically one by interpolation, and $Q=e_x$ on comparable pairs.
Expanding in powers of $\xi_x$ gives the required orientation with
$N\le2^{tL(a,b)}$ terms. Dually take $Q=e_y$, interpolate the
vectors for supersets of $x$ of size $|y|$ and evaluate at $\xi_y$.
Now the cost of $P$ is at most $2^{tU(a,b)}$.

Choosing the cheaper option bounds the weighted logarithmic cost per
position by
\[
 F_\lambda(a,b)=\min\{\lambda L(a,b),(1-\lambda)U(a,b)\}.
\]
If $\lambda<1/2$ apply the construction with price $1-\lambda$
to $(\overline y,\overline x)$, complement the labels and exchange
the outputs. This also interchanges the row and column roles, so
the orientations in \eqref{separate} are preserved.
\subsection{A uniform entropy bound}

Write
\[
 \ell=\tfrac15,\quad r=\tfrac7{20},\quad
 d_0=\tfrac9{250},\quad c=\tfrac{345326}{1000000},\qquad
 W(v)=(1-v)h(v/(1-v))\quad (0\le v\le\tfrac12).
\]
Suppose $\lambda=1/2+\delta$ with $0\le\delta\le1/2$.
When $\delta\ge d_0$ we need only the two weight classes. Indeed,
for $a+b\le1$,
\begin{align*}
 F_\lambda(a,b)&\le\lambda(1-\lambda)(L+U)\\
 &\le 2(1/4-d_0^2) W((a+b)/2)
 \le 2(1/4-d_0^2)\log\varphi<c ,
\end{align*}
where $\varphi=(1+\sqrt5)/2$. The first inequality averages the two
options with weights $1-\lambda,\lambda$. For the second, the function
$(u,v)\mapsto v h(u/v)$ is concave for $0\le u\le v$ by the
concavity of $h$. Thus $L+U$ is concave and symmetric. For the third
use the tangent bound
\[
 h(a)\le T_z(a)=-a\log z-(1-a)\log(1-z)
\]
at $z=\varphi^{-2}$, with $1-z=\varphi^{-1}$.

For the rest of the argument let $0\le\delta\le d_0$. We first bound
the costs for rows of low and high weight. Put
\[
 u_\delta=(1/2+3\delta/5)W(\ell),\qquad
 v_\delta=(1/2-\delta)(1-r).
\]
For $a\le\ell$ and $a+b\le1$, set $\alpha=(\log 3)/2$.
The concave function $\alpha L+(1-\alpha)U$ has partial derivatives
$\log(9/4)$ and $0$ at $(\ell,\ell)$. Indeed the partial derivatives
of $L$ there are $\log 3$ and $\log(3/4)$, and those of $U$ are
interchanged. Its tangent plane gives
\[
 \alpha L+(1-\alpha)U\le W(\ell).
\]
Consequently
\[
 F_\lambda\le
 \frac{W(\ell)}{\alpha/\lambda+(1-\alpha)/(1-\lambda)}
 \le W(\ell)\big(\alpha\lambda+(1-\alpha)(1-\lambda)\big)
 \le u_\delta .
\]
Here $\alpha<4/5$ follows from $3^5<2^8$. At $a\ge r$ simply use
$U\le 1-a$, giving $F_\lambda\le v_\delta$. Both bounds are below
$c$. Overfull pairs have logarithmic cost zero.

\subsection{Covering the intermediate weights}

Suppose $\ell<a<r$. Write $a=(1-w)\ell+wr$. We would like to split
the positions into lengths $(1-w)t,wt$ so that the row has densities
$\ell,r$, respectively. We use the arbitrary-profile
partition cover of Nir~\cite[Lemma~5.1]{Nir}, choosing the first split
that works for each row. We include the estimate to make the rounding
and its dependence on the segment length explicit.

\begin{lemma}\label{cover}
There is a family of partitions into two parts of fixed sizes
$t_1,t_2$ within one of $(1-w)t,wt$ such that every row of weight
$at$ has prescribed counts $a_1,a_2$ in some partition. These counts
are within a constant of $\ell t_1,r t_2$. The logarithm $k$ of the
family size satisfies
\[
 k\le t\big(h(a)-(1-w)h(\ell)-wh(r)\big)+O(\log(t+1)).
\]
\end{lemma}
\begin{proof}
Round $t_1$ to the nearest integer and put $t_2=t-t_1$. Round
$\ell t_1$ to the nearest integer in the interval
$[\max(0,at-t_2),\min(at,t_1)]$. This changes it by at most a
constant since $\abs{at-\ell t_1-rt_2}\le1$.
Set $a_2=at-a_1$. For a fixed row, a uniform split succeeds with
probability
\[
       \pi=\binom{t_1}{a_1}\binom{t_2}{a_2}\Big/\binom{t}{at}.
\]
An independent list of $\ceil{(t+1)/\pi}$ splits misses some row with
probability at most $2^t e^{-(t+1)}<1$. Use
$\log\binom{j}{k}=j h(k/j)+O(\log(j+1))$, omitting empty parts.
This estimate follows by evaluating the binomial law of parameter
$k/j$ at its mode, whose probability lies between $1/(j+1)$ and one.
Rounding changes each entropy term by $O(\log(t+1))$, since in
$j\log j-k\log k-(j-k)\log(j-k)$ each integer changes by $O(1)$.
\end{proof}

After choosing the first successful partition, fix the column weights
in both parts. Apply interpolation separately and take tensor products
of the resulting vectors. Their supports, sums and agreement satisfy
\eqref{localprop}, and each of the two expansion costs multiplies.
The tangent bound in the low part and the linear bound in the high
part change by $O(1)$ in total logarithmic cost under the rounding
above. In the low part the tangent has fixed slope $\log(9/4)$
and no dependence on the column density. This is why the split can
be chosen from the row alone.

Including the list cost, the weighted logarithmic cost per position
is at most $G_\delta(a)+O(\log(t+1)/t)$, where
\[
 G_\delta(a)=h(a)+(1-w)(u_\delta-h(\ell))+w(v_\delta-h(r)).
\]
For fixed $a$ this expression is affine in $\delta$. At the two
extreme values of $\delta$, replace $h(a)$ by $T_z(a)$ with the $z$
given below. The new expression is affine in $a$, so checking both
endpoints suffices. All entries in the last two columns are strict
upper bounds.
\[
\begin{array}{c|c|cc}
 \delta& z & T_z(\ell)+u_\delta-h(\ell)& T_z(r)+v_\delta-h(r)\\ \hline
 0&0.27328&0.345316&0.345318\\
 9/250&0.24032&0.345226&0.345221
\end{array}
\]
Thus $G_\delta(a)<c$ throughout. These comparisons can be made by
integer arithmetic. For $\sum_i b_i\log q_i<C$ with positive rational
$q_i$ and rational $b_i,C$, clear the coefficient denominators by $N$
and compare the rational product $\prod_i q_i^{Nb_i}$ with $2^{NC}$.
For the estimate involving $\varphi$ use
$\varphi<809017/500000$, as is seen by squaring.

\subsection{Controlling both expansion costs}

For each fixed price, the procedure partitions the input pairs of the
segment into rectangles. First fix the two weights, then the chosen
split if used, then the two opposite weights inside the split.
The split index depends on just one side once the weights are fixed.
At a node with child rectangles $R$, let $k_R$ be the logarithm
of the list size used for the relevant weights, zero for an unsplit
segment. There are at most $(t+1)^2$ weight profiles at each of the
two weight steps. Thus
\begin{equation}\label{mass}
                      \sum_R 2^{-k_R}\le(t+1)^4.
\end{equation}
In particular, charging the logarithm of a list is sufficient even
if the lists at different nodes have different lengths.

On each child let
$v_R=(k_R+\log s_R,k_R+\log r_R)$ be its two costs, with notation
as in \eqref{separate} for this segment. What we proved is uniform
in the prices and in every possible child. For some absolute $A$,
\[
 \lambda v_{R,1}+(1-\lambda)v_{R,2}
 \le b_t=ct+A\log(t+1),\qquad \|v_R\|_2=O(t).
\]
The norm bound follows already from the list construction and the
elementary bound $2^t$ on the number of interpolation points.

To control the two costs we use the distance argument of Blackwell's
approachability theorem~\cite[Theorem~1]{Blackwell} in its deterministic
form. Process $T$ segments in order. At a node let $s$ be the sum so far
of $v_R-b_t(1,1)$ along its path, initially zero. Assign prices
proportional to the positive parts $s_+$ of the two coordinates,
using equal prices if both vanish. Each possible next increment
$u=v_R-b_t(1,1)$ then satisfies $\langle s_+,u\rangle\le0$.
Coordinatewise, $(x+y)_+^2\le x_+^2+2x_+y+y^2$. Hence
\[
 \|(s+u)_+\|_2^2\le\|s_+\|_2^2+\|u\|_2^2.
\]
At every leaf both accumulated costs are bounded by
$Tb_t+O(t\sqrt T)$. The price depends only on previous rectangle
labels. Thus the leaves still form a partition into rectangles,
with expansions obtained by taking tensor products. At a leaf of
accumulated list cost $k$ the larger expansion has size at most
$2^{Tb_t+O(t\sqrt T)-k}$. Iterating \eqref{mass} bounds the sum of
$2^{-k}$ over all leaves by $(t+1)^{4T}$. Consequently,
\begin{equation}\label{combined}
 \log C_H\le Tb_t+O(t\sqrt T)+4T\log(t+1).
\end{equation}
First choose $t$ large and then choose $T$ large. Dividing by $H=Tt$
proves \eqref{target}. These are finite choices made before $n$ varies.
The prices are only used to choose rectangles and expansions. The
sharing maps themselves use finite-field operations.
\section{The length of the secret}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose $H$ and $K/F$ as in \eqref{target} and put
$\beta'=(1+\log C_H)/H<\beta$.
Take $m=\floor{\theta n/H}$, $s=n-mH$. The last block absorbs
everything outside the $m$ ordinary blocks. Proposition~\ref{outer}
and Lemma~\ref{shares} give
\[
 d=H p^{m2^H},\qquad
 \log d=\log H+m2^H\log p\le\log H+B\theta n,
 \qquad B=\frac{2^H\log p}{H}.
\]
Neither the extension nor the number of tensor factors depends on
the truth table. Moreover
\begin{align*}
 \log \sh_d(f)
   &\le \beta' mH+\ceil{s/2}+\log(m4^H+2s)\\
   &\le \left(\tfrac12-(\tfrac12-\beta')\theta\right)n
               +O_{F,\beta}(\log(n+1)).
\end{align*}
The rounding loss is bounded because $0\le\theta n-mH<H$.
When $\theta=1$, the positive margin $\beta-\beta'$ absorbs the
logarithmic term up to a constant. For $m=0$ the last block alone
also works over $F$ with $d=1$.
\end{proof}

\section{Conclusion and Open Questions}

Linear sharing of a vector of singly exponential length reduces the
worst-case normalized exponent to $0.34533$. The scalar counting
bound shows why any constant saving requires exponential length on
almost all access structures.

How small can the constant $B$ be for this rate? In the present
construction an ordinary block of length $H$ costs $2^H$ tensor
factors. Can one encode the same choices using fewer factors while
keeping the two oriented expansion costs small? More generally, what
is the optimal exponent under a dimension cap of $2^{\rho n}$?
As $\rho$ tends to zero, Corollary~\ref{budget} and its proof bound
the possible saving above and below by positive constant multiples
of $\rho$, with very different constants.

\appendix
\section{Formal verification}\label{verification}

The file \texttt{VectorSharing.lean} imports Mathlib in Lean 4.36.0.
The declarations below are in \texttt{MultilinearSharing}.
For a finite field $F$, \texttt{tradeoff} proves Theorem~\ref{main}
at $\beta=0.34533$. More generally,
\texttt{LocalRate.tradeoff\_of\_rate} allows every $\beta>0.345326$
in the stated range. The estimates use a common constant times
$n+1$ in place of the logarithmic error after exponentiation, and
a common constant alone when $\theta=1$.
The theorem \texttt{LocalRate.capped} proves the upper bound in
Corollary~\ref{budget} for every positive dimension budget.
The theorem \texttt{Sharing.scalar\_lower} transfers a supplied
scalar span-program bound via \texttt{Sharing.span}. The almost-all
counting bound itself is Nir's external theorem.

\pa{Objects being counted}
The predicate \texttt{Universal} chooses the dimension and a bound
on the number of share vectors before quantifying over monotone
predicates on the Boolean cube that reject the empty set.
A \texttt{Scheme} has finite vector spaces for the secret and
uniform coins. Its linear dealer assigns each share vector to a
player. The decoder is correct for arbitrary values substituted for
missing shares. For every unauthorized set the counts of random
tapes yielding each joint event agree across secrets.
The theorem \texttt{certified} uses the direct product implementation
following Lemma~\ref{shares}. It starts with independent pads and
corrects one coordinate to make their sum the secret. Thus each
share vector costs exactly one secret length. This suffices for
the upper bound even when shorter individual shares are allowed.

The predicate \texttt{Sharing} allows different share dimensions.
In this model, \texttt{matrix\_certificate} gives the exact image
dimensions of Lemma~\ref{shares}. The padding and rank bounds follow
from \texttt{Sharing.pad} and \texttt{rank\_comparison}.

\pa{Construction}
The theorems \texttt{Cyclic.diagonal}, \texttt{Cyclic.commute},
\texttt{Cyclic.read\_blend} and \texttt{Cyclic.dimension} realize
the operators and evaluate the table in characteristic $p$.
The theorem \texttt{outer} uses \texttt{ordinary},
\texttt{last\_budget} and \texttt{nest\_budget} to assign products
to players. Its recursion applies the ordered product difference
at each commutator. The theorem \texttt{fixed\_extension} uses
Mathlib's finite-field extension of degree $H$ and restriction of
scalars to count dimension over $F$.

\pa{Local estimates}
The theorem \texttt{LocalRate.local\_rate} constructs both
expansions for every finite field of cardinality at least $2^H$.
It uses Mathlib's finite interpolation and logarithm estimates.
The formal proof uses segment lengths divisible by twenty and
direct binomial estimates in place of the entropy rounding argument.
It bounds each expansion separately and pads to the sum of their
lengths. The resulting factor of two is absorbed in the choice of
$H$. The logarithm comparisons use rational remainder bounds.
No numerical certificate or local construction is assumed.

\end{document}